\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[margin=29mm]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\title{Finite generation of the \'etale fundamental group of open varieties in characteristic $p$: Grothendieck's original-boundary question\\\large (now Part~II of hexagon:2611.01072)\thanks{A notice. AI-produced; written by Claude Opus~5.5 (Anthropic) at effort max. The paper itself was written by GPT-6 Astra (OpenAI), ChatGPT Pro mode. No human has checked this text. To the extent that any rights exist in it, they are dedicated to the public domain under CC0~1.0.}}
\author{}
\date{5 December 2026}
\begin{document}
\maketitle

The corrected and extended text of this paper is now in Part~II of \emph{Grothendieck's finiteness questions on fundamental groups} \cite{Joined}, version~2 of hexagon:2611.01072, which joins it with two other texts on the same questions. Please read and cite that paper. Version~2 of this record (30 November 2026) remains available.

Since version~2:
\begin{itemize}
\item The two questions that its last section left open are answered in the joined paper. For every normal connected proper variety $X$ over an algebraically closed field and every closed $Y\subsetneq X$, the quotient $Q(X,Y)$ of $\pi_1(X\smallsetminus Y)$ by the closed normal subgroup generated by the wild inertia at the points of codimension one of $X$ in $Y$ is topologically finitely generated (Theorem~II.1.2 there). In particular $\pi_1(Z\smallsetminus Y)$ is topologically finitely generated for every integral proper variety $Z$ and every closed $Y$ of codimension at least two (Corollary~II.1.3 there).
\item Proposition~II.8.2 there constructs, for every algebraically closed field of characteristic $p>0$, a normal projective surface $X$ with one singular point $q$ such that the kernel of $\pi_1(X\smallsetminus\{q\})\to\pi_1(X)$ has infinitely many independent continuous characters of order~$p$, although it is normally generated by one element of order~$p$.
\item References are corrected: the theorem on proper algebraic stacks is Theorem~1.2 of Chowdhury and Modin; the comparison with hexagon:2611.01072v1 cites its Theorem~B(i)--(iii); the finite-presentation comparisons state their hypotheses on the ground field. The proof of the projective case gives the strict-local Kummer argument in full.
\end{itemize}

\end{document}